\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{ouropenbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Simple Cubic Graphs with Divisorial Gonality 4 and Multiplicity-Free Gonality 5: Complete Order Characterization},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C57, 05C35, 14T20},
  pdfkeywords={divisorial gonality, multiplicity-free gonality, cubic graphs, chip-firing, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\ouropen@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\ouropen@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\ouropen@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\ouropen@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\gon}{\mathrm{gon}}
\newcommand{\mfgon}{\mathrm{mfgon}}

\providecommand{\val}[1]{%
  \ifstrequal{#1}{NW4}{2704}{%
  \ifstrequal{#1}{NX4}{10{,}007}{%
  \ifstrequal{#1}{bound3W}{2614}{%
  \ifstrequal{#1}{bound3X}{9674}{%
  \ifstrequal{#1}{c0W}{672}{%
  \ifstrequal{#1}{c0W_mod_s}{37}{%
  \ifstrequal{#1}{c0X}{2487}{%
  \ifstrequal{#1}{c0X_mod_s}{137}{%
  \ifstrequal{#1}{census_classes}{27}{%
  \ifstrequal{#1}{census_g3}{6}{%
  \ifstrequal{#1}{census_g4}{21}{%
  \ifstrequal{#1}{census_gaps}{0}{%
  \ifstrequal{#1}{census_leaves}{519}{%
  \ifstrequal{#1}{char_replay_k}{9}{%
  \ifstrequal{#1}{classes_n10}{19}{%
  \ifstrequal{#1}{classes_n4}{1}{%
  \ifstrequal{#1}{classes_n6}{2}{%
  \ifstrequal{#1}{classes_n8}{5}{%
  \ifstrequal{#1}{core_w_edges}{11}{%
  \ifstrequal{#1}{core_w_order}{8}{%
  \ifstrequal{#1}{core_x_edges}{20}{%
  \ifstrequal{#1}{core_x_order}{14}{%
  \ifstrequal{#1}{exhaustive_divisors}{208{,}792}{%
  \ifstrequal{#1}{exhaustive_graphs}{12}{%
  \ifstrequal{#1}{exhaustive_max_order}{34}{%
  \ifstrequal{#1}{fig_t_max}{6}{%
  \ifstrequal{#1}{fold_moves_total}{297}{%
  \ifstrequal{#1}{fold_replay_t}{8}{%
  \ifstrequal{#1}{fourSW}{508}{%
  \ifstrequal{#1}{fourSX}{1880}{%
  \ifstrequal{#1}{gon_K33}{3}{%
  \ifstrequal{#1}{gon_K4}{3}{%
  \ifstrequal{#1}{gon_cube}{4}{%
  \ifstrequal{#1}{gon_petersen}{4}{%
  \ifstrequal{#1}{gon_prism}{3}{%
  \ifstrequal{#1}{hvW0}{418}{%
  \ifstrequal{#1}{hvW1}{184}{%
  \ifstrequal{#1}{hvW2}{0}{%
  \ifstrequal{#1}{hvW3}{286}{%
  \ifstrequal{#1}{hvW4}{146}{%
  \ifstrequal{#1}{hvW5}{296}{%
  \ifstrequal{#1}{hvW6}{144}{%
  \ifstrequal{#1}{hvW7}{110}{%
  \ifstrequal{#1}{hvX0}{1096}{%
  \ifstrequal{#1}{hvX1}{544}{%
  \ifstrequal{#1}{hvX10}{540}{%
  \ifstrequal{#1}{hvX11}{683}{%
  \ifstrequal{#1}{hvX12}{531}{%
  \ifstrequal{#1}{hvX13}{1547}{%
  \ifstrequal{#1}{hvX2}{0}{%
  \ifstrequal{#1}{hvX3}{538}{%
  \ifstrequal{#1}{hvX4}{538}{%
  \ifstrequal{#1}{hvX5}{535}{%
  \ifstrequal{#1}{hvX6}{1058}{%
  \ifstrequal{#1}{hvX7}{409}{%
  \ifstrequal{#1}{hvX8}{537}{%
  \ifstrequal{#1}{hvX9}{537}{%
  \ifstrequal{#1}{jac_replay_t}{8}{%
  \ifstrequal{#1}{jac_w0}{4720}{%
  \ifstrequal{#1}{l5_edges}{12}{%
  \ifstrequal{#1}{l5_genus}{5}{%
  \ifstrequal{#1}{l5_gon}{4}{%
  \ifstrequal{#1}{l5_members}{6}{%
  \ifstrequal{#1}{l5_order}{8}{%
  \ifstrequal{#1}{lapW_p}{254}{%
  \ifstrequal{#1}{lapX_p}{940}{%
  \ifstrequal{#1}{lb_eff3_total}{34{,}464}{%
  \ifstrequal{#1}{lb_mf4_total}{174{,}328}{%
  \ifstrequal{#1}{lean_abstract}{6 of 6}{%
  \ifstrequal{#1}{lean_main}{6 of 6}{%
  \ifstrequal{#1}{leaves_n10}{483}{%
  \ifstrequal{#1}{leaves_n4}{1}{%
  \ifstrequal{#1}{leaves_n6}{2}{%
  \ifstrequal{#1}{leaves_n8}{33}{%
  \ifstrequal{#1}{main_count}{6}{%
  \ifstrequal{#1}{moebius_max_n}{24}{%
  \ifstrequal{#1}{multi_classes}{120}{%
  \ifstrequal{#1}{multi_classes_n10}{91}{%
  \ifstrequal{#1}{multi_classes_n2}{1}{%
  \ifstrequal{#1}{multi_classes_n4}{2}{%
  \ifstrequal{#1}{multi_classes_n6}{6}{%
  \ifstrequal{#1}{multi_classes_n8}{20}{%
  \ifstrequal{#1}{multi_max_gon}{4}{%
  \ifstrequal{#1}{multi_nonsimple}{93}{%
  \ifstrequal{#1}{port_x_q}{13}{%
  \ifstrequal{#1}{rank_inputs_distinct}{218{,}770}{%
  \ifstrequal{#1}{rank_tests_total}{243{,}256}{%
  \ifstrequal{#1}{s4b_hits_W}{7}{%
  \ifstrequal{#1}{s4b_hits_X}{14}{%
  \ifstrequal{#1}{s4b_triples_W}{220}{%
  \ifstrequal{#1}{s4b_triples_X}{816}{%
  \ifstrequal{#1}{s4b_valid_W}{1}{%
  \ifstrequal{#1}{s4b_valid_X}{6}{%
  \ifstrequal{#1}{s5_nb0_W}{0}{%
  \ifstrequal{#1}{s5_nb0_X}{4}{%
  \ifstrequal{#1}{s5_nb1_W}{2}{%
  \ifstrequal{#1}{s5_nb1_X}{2}{%
  \ifstrequal{#1}{sW}{127}{%
  \ifstrequal{#1}{sX}{470}{%
  \ifstrequal{#1}{t0_tags_W}{10}{%
  \ifstrequal{#1}{t0_tags_X}{16}{%
  \ifstrequal{#1}{uniq_overlap}{24{,}486}{%
  \ifstrequal{#1}{uniq_tests}{34{,}464}{%
  \ifstrequal{#1}{w0_edges}{18}{%
  \ifstrequal{#1}{w0_eff3}{364}{%
  \ifstrequal{#1}{w0_fold_size}{6}{%
  \ifstrequal{#1}{w0_mf4}{495}{%
  \ifstrequal{#1}{w0_mf5_tot}{792}{%
  \ifstrequal{#1}{w0_mf5_win}{48}{%
  \ifstrequal{#1}{w0_mf_last}{11}{%
  \ifstrequal{#1}{w0_order}{12}{%
  \ifstrequal{#1}{w0_pos4_at0}{2}{%
  \ifstrequal{#1}{w1_mf5_tot}{4368}{%
  \ifstrequal{#1}{w1_mf5_win}{65}{%
  \ifstrequal{#1}{w2_mf5_tot}{15{,}504}{%
  \ifstrequal{#1}{w2_mf5_win}{101}{%
  \ifstrequal{#1}{w3_mf5_tot}{42{,}504}{%
  \ifstrequal{#1}{w3_mf5_win}{147}{%
  \ifstrequal{#1}{w4_mf5_win}{199}{%
  \ifstrequal{#1}{w5_mf5_win}{261}{%
  \ifstrequal{#1}{w6_mf5_win}{329}{%
  \ifstrequal{#1}{w_last_order}{32}{%
  \ifstrequal{#1}{w_t_max}{5}{%
  \ifstrequal{#1}{winW_h}{1598}{%
  \ifstrequal{#1}{winW_t0}{926}{%
  \ifstrequal{#1}{winX_h}{5914}{%
  \ifstrequal{#1}{winX_t0}{3427}{%
  \ifstrequal{#1}{x0_edges}{21}{%
  \ifstrequal{#1}{x0_fold_size}{8}{%
  \ifstrequal{#1}{x0_mf5_tot}{2002}{%
  \ifstrequal{#1}{x0_mf5_win}{35}{%
  \ifstrequal{#1}{x0_order}{14}{%
  \ifstrequal{#1}{x1_mf5_tot}{8568}{%
  \ifstrequal{#1}{x1_mf5_win}{10}{%
  \ifstrequal{#1}{x2_mf5_tot}{26{,}334}{%
  \ifstrequal{#1}{x2_mf5_win}{19}{%
  \ifstrequal{#1}{x3_mf5_tot}{65{,}780}{%
  \ifstrequal{#1}{x3_mf5_win}{30}{%
  \ifstrequal{#1}{x4_mf5_win}{47}{%
  \ifstrequal{#1}{x5_mf5_win}{66}{%
  \ifstrequal{#1}{x6_mf5_win}{91}{%
  \ifstrequal{#1}{x_last_order}{34}{%
  \ifstrequal{#1}{x_mf_chain_vertex}{14}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{NW4}{two thousand seven hundred four}{%
  \ifstrequal{#1}{NX4}{ten thousand seven}{%
  \ifstrequal{#1}{bound3W}{two thousand six hundred fourteen}{%
  \ifstrequal{#1}{bound3X}{nine thousand six hundred seventy-four}{%
  \ifstrequal{#1}{c0W}{six hundred seventy-two}{%
  \ifstrequal{#1}{c0W_mod_s}{thirty-seven}{%
  \ifstrequal{#1}{c0X}{two thousand four hundred eighty-seven}{%
  \ifstrequal{#1}{c0X_mod_s}{one hundred thirty-seven}{%
  \ifstrequal{#1}{census_classes}{twenty-seven}{%
  \ifstrequal{#1}{census_g3}{six}{%
  \ifstrequal{#1}{census_g4}{twenty-one}{%
  \ifstrequal{#1}{census_gaps}{zero}{%
  \ifstrequal{#1}{census_leaves}{five hundred nineteen}{%
  \ifstrequal{#1}{char_replay_k}{nine}{%
  \ifstrequal{#1}{classes_n10}{nineteen}{%
  \ifstrequal{#1}{classes_n4}{one}{%
  \ifstrequal{#1}{classes_n6}{two}{%
  \ifstrequal{#1}{classes_n8}{five}{%
  \ifstrequal{#1}{core_w_edges}{eleven}{%
  \ifstrequal{#1}{core_w_order}{eight}{%
  \ifstrequal{#1}{core_x_edges}{twenty}{%
  \ifstrequal{#1}{core_x_order}{fourteen}{%
  \ifstrequal{#1}{exhaustive_divisors}{two hundred eight thousand seven hundred ninety-two}{%
  \ifstrequal{#1}{exhaustive_graphs}{twelve}{%
  \ifstrequal{#1}{exhaustive_max_order}{thirty-four}{%
  \ifstrequal{#1}{fig_t_max}{six}{%
  \ifstrequal{#1}{fold_moves_total}{two hundred ninety-seven}{%
  \ifstrequal{#1}{fold_replay_t}{eight}{%
  \ifstrequal{#1}{fourSW}{five hundred eight}{%
  \ifstrequal{#1}{fourSX}{one thousand eight hundred eighty}{%
  \ifstrequal{#1}{gon_K33}{three}{%
  \ifstrequal{#1}{gon_K4}{three}{%
  \ifstrequal{#1}{gon_cube}{four}{%
  \ifstrequal{#1}{gon_petersen}{four}{%
  \ifstrequal{#1}{gon_prism}{three}{%
  \ifstrequal{#1}{hvW0}{four hundred eighteen}{%
  \ifstrequal{#1}{hvW1}{one hundred eighty-four}{%
  \ifstrequal{#1}{hvW2}{zero}{%
  \ifstrequal{#1}{hvW3}{two hundred eighty-six}{%
  \ifstrequal{#1}{hvW4}{one hundred forty-six}{%
  \ifstrequal{#1}{hvW5}{two hundred ninety-six}{%
  \ifstrequal{#1}{hvW6}{one hundred forty-four}{%
  \ifstrequal{#1}{hvW7}{one hundred ten}{%
  \ifstrequal{#1}{hvX0}{one thousand ninety-six}{%
  \ifstrequal{#1}{hvX1}{five hundred forty-four}{%
  \ifstrequal{#1}{hvX10}{five hundred forty}{%
  \ifstrequal{#1}{hvX11}{six hundred eighty-three}{%
  \ifstrequal{#1}{hvX12}{five hundred thirty-one}{%
  \ifstrequal{#1}{hvX13}{one thousand five hundred forty-seven}{%
  \ifstrequal{#1}{hvX2}{zero}{%
  \ifstrequal{#1}{hvX3}{five hundred thirty-eight}{%
  \ifstrequal{#1}{hvX4}{five hundred thirty-eight}{%
  \ifstrequal{#1}{hvX5}{five hundred thirty-five}{%
  \ifstrequal{#1}{hvX6}{one thousand fifty-eight}{%
  \ifstrequal{#1}{hvX7}{four hundred nine}{%
  \ifstrequal{#1}{hvX8}{five hundred thirty-seven}{%
  \ifstrequal{#1}{hvX9}{five hundred thirty-seven}{%
  \ifstrequal{#1}{jac_replay_t}{eight}{%
  \ifstrequal{#1}{jac_w0}{four thousand seven hundred twenty}{%
  \ifstrequal{#1}{l5_edges}{twelve}{%
  \ifstrequal{#1}{l5_genus}{five}{%
  \ifstrequal{#1}{l5_gon}{four}{%
  \ifstrequal{#1}{l5_members}{six}{%
  \ifstrequal{#1}{l5_order}{eight}{%
  \ifstrequal{#1}{lapW_p}{two hundred fifty-four}{%
  \ifstrequal{#1}{lapX_p}{nine hundred forty}{%
  \ifstrequal{#1}{lb_eff3_total}{thirty-four thousand four hundred sixty-four}{%
  \ifstrequal{#1}{lb_mf4_total}{one hundred seventy-four thousand three hundred twenty-eight}{%
  \ifstrequal{#1}{leaves_n10}{four hundred eighty-three}{%
  \ifstrequal{#1}{leaves_n4}{one}{%
  \ifstrequal{#1}{leaves_n6}{two}{%
  \ifstrequal{#1}{leaves_n8}{thirty-three}{%
  \ifstrequal{#1}{main_count}{six}{%
  \ifstrequal{#1}{moebius_max_n}{twenty-four}{%
  \ifstrequal{#1}{multi_classes}{one hundred twenty}{%
  \ifstrequal{#1}{multi_classes_n10}{ninety-one}{%
  \ifstrequal{#1}{multi_classes_n2}{one}{%
  \ifstrequal{#1}{multi_classes_n4}{two}{%
  \ifstrequal{#1}{multi_classes_n6}{six}{%
  \ifstrequal{#1}{multi_classes_n8}{twenty}{%
  \ifstrequal{#1}{multi_max_gon}{four}{%
  \ifstrequal{#1}{multi_nonsimple}{ninety-three}{%
  \ifstrequal{#1}{port_x_q}{thirteen}{%
  \ifstrequal{#1}{rank_inputs_distinct}{two hundred eighteen thousand seven hundred seventy}{%
  \ifstrequal{#1}{rank_tests_total}{two hundred forty-three thousand two hundred fifty-six}{%
  \ifstrequal{#1}{s4b_hits_W}{seven}{%
  \ifstrequal{#1}{s4b_hits_X}{fourteen}{%
  \ifstrequal{#1}{s4b_triples_W}{two hundred twenty}{%
  \ifstrequal{#1}{s4b_triples_X}{eight hundred sixteen}{%
  \ifstrequal{#1}{s4b_valid_W}{one}{%
  \ifstrequal{#1}{s4b_valid_X}{six}{%
  \ifstrequal{#1}{s5_nb0_W}{zero}{%
  \ifstrequal{#1}{s5_nb0_X}{four}{%
  \ifstrequal{#1}{s5_nb1_W}{two}{%
  \ifstrequal{#1}{s5_nb1_X}{two}{%
  \ifstrequal{#1}{sW}{one hundred twenty-seven}{%
  \ifstrequal{#1}{sX}{four hundred seventy}{%
  \ifstrequal{#1}{t0_tags_W}{ten}{%
  \ifstrequal{#1}{t0_tags_X}{sixteen}{%
  \ifstrequal{#1}{uniq_overlap}{twenty-four thousand four hundred eighty-six}{%
  \ifstrequal{#1}{uniq_tests}{thirty-four thousand four hundred sixty-four}{%
  \ifstrequal{#1}{w0_edges}{eighteen}{%
  \ifstrequal{#1}{w0_eff3}{three hundred sixty-four}{%
  \ifstrequal{#1}{w0_fold_size}{six}{%
  \ifstrequal{#1}{w0_mf4}{four hundred ninety-five}{%
  \ifstrequal{#1}{w0_mf5_tot}{seven hundred ninety-two}{%
  \ifstrequal{#1}{w0_mf5_win}{forty-eight}{%
  \ifstrequal{#1}{w0_mf_last}{eleven}{%
  \ifstrequal{#1}{w0_order}{twelve}{%
  \ifstrequal{#1}{w0_pos4_at0}{two}{%
  \ifstrequal{#1}{w1_mf5_tot}{four thousand three hundred sixty-eight}{%
  \ifstrequal{#1}{w1_mf5_win}{sixty-five}{%
  \ifstrequal{#1}{w2_mf5_tot}{fifteen thousand five hundred four}{%
  \ifstrequal{#1}{w2_mf5_win}{one hundred one}{%
  \ifstrequal{#1}{w3_mf5_tot}{forty-two thousand five hundred four}{%
  \ifstrequal{#1}{w3_mf5_win}{one hundred forty-seven}{%
  \ifstrequal{#1}{w4_mf5_win}{one hundred ninety-nine}{%
  \ifstrequal{#1}{w5_mf5_win}{two hundred sixty-one}{%
  \ifstrequal{#1}{w6_mf5_win}{three hundred twenty-nine}{%
  \ifstrequal{#1}{w_last_order}{thirty-two}{%
  \ifstrequal{#1}{w_t_max}{five}{%
  \ifstrequal{#1}{winW_h}{one thousand five hundred ninety-eight}{%
  \ifstrequal{#1}{winW_t0}{nine hundred twenty-six}{%
  \ifstrequal{#1}{winX_h}{five thousand nine hundred fourteen}{%
  \ifstrequal{#1}{winX_t0}{three thousand four hundred twenty-seven}{%
  \ifstrequal{#1}{x0_edges}{twenty-one}{%
  \ifstrequal{#1}{x0_fold_size}{eight}{%
  \ifstrequal{#1}{x0_mf5_tot}{two thousand two}{%
  \ifstrequal{#1}{x0_mf5_win}{thirty-five}{%
  \ifstrequal{#1}{x0_order}{fourteen}{%
  \ifstrequal{#1}{x1_mf5_tot}{eight thousand five hundred sixty-eight}{%
  \ifstrequal{#1}{x1_mf5_win}{ten}{%
  \ifstrequal{#1}{x2_mf5_tot}{twenty-six thousand three hundred thirty-four}{%
  \ifstrequal{#1}{x2_mf5_win}{nineteen}{%
  \ifstrequal{#1}{x3_mf5_tot}{sixty-five thousand seven hundred eighty}{%
  \ifstrequal{#1}{x3_mf5_win}{thirty}{%
  \ifstrequal{#1}{x4_mf5_win}{forty-seven}{%
  \ifstrequal{#1}{x5_mf5_win}{sixty-six}{%
  \ifstrequal{#1}{x6_mf5_win}{ninety-one}{%
  \ifstrequal{#1}{x_last_order}{thirty-four}{%
  \ifstrequal{#1}{x_mf_chain_vertex}{fourteen}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{lean_abstract}{6 of 6}{%
  \ifstrequal{#1}{lean_main}{6 of 6}{%
  \textbf{[MISSING RATIO: #1]}}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{census_rows}{%
4 & 1 & 1 & 1 & 0 & 0 \\
6 & 2 & 2 & 2 & 0 & 0 \\
8 & 33 & 5 & 1 & 4 & 0 \\
10 & 483 & 19 & 2 & 17 & 0 \\
  }{%
  \ifstrequal{#1}{census_total}{Total & 519 & 27 & 6 & 21 & 0 \\}{%
  \ifstrequal{#1}{chain_rows}{%
$W_{0}$ & 12 & 18 & 6 & 4{,}720 \\
$W_{1}$ & 16 & 24 & 8 & 54{,}016 \\
$W_{2}$ & 20 & 30 & 10 & 562{,}176 \\
$W_{3}$ & 24 & 36 & 12 & 5{,}537{,}792 \\
\midrule
$X_{0}$ & 14 & 21 & 8 & 22{,}383 \\
$X_{1}$ & 18 & 27 & 10 & 314{,}424 \\
$X_{2}$ & 22 & 33 & 12 & 3{,}598{,}272 \\
$X_{3}$ & 26 & 39 & 14 & 37{,}449{,}216 \\
  }{%
  \textbf{[MISSING TABLE: #1]}}}}%
}

\title[Simple Cubic Graphs with Divisorial Gonality 4...]{Simple Cubic Graphs with Divisorial Gonality 4 and Multiplicity-Free Gonality 5: Complete Order Characterization}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 6, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/cubic-gonality-gap-4-5}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Dean, Everett, and Morrison asked whether a 3-regular graph can have divisorial gonality strictly below its multiplicity-free gonality. For simple graphs we settle every order: a connected simple 3-regular graph $G$ on $n$ vertices with $\mathrm{gon}(G)=4$ and $\mathrm{mfgon}(G)=5$ exists if and only if $n$ is even and $n \ge 12$, and any strict gap $\mathrm{gon}(G) < \mathrm{mfgon}(G)$ likewise occurs if and only if $n$ is even and $n \ge 12$. The witnesses are a 12-vertex graph $W_0$ with $\mathrm{gon}(W_0) = 4$ and $\mathrm{mfgon}(W_0) = 5$ and two diamond-chain families, $W_t$ on $12 + 4t$ vertices and $X_t$ on $14 + 4t$ vertices, with gonality 4 and multiplicity-free gonality 5 for all $t \ge 0$. The lower bounds use Dhar's burning algorithm and integer harmonic characters. Below 12 vertices, every connected simple cubic graph satisfies $\mathrm{gon}(G) = \mathrm{mfgon}(G) \le 4$. Main results: 6 of 6 in pure-core Lean 4, with no sorry and only standard axioms. Companion page and archive: \url{https://mathdiscoveries.org/results/cubic-gonality-gap-4-5}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
In the chip-firing game on a finite connected graph $G$, firing a vertex sends one chip
along each incident edge. A chip placement wins if every vertex $v$ can receive a chip
through legal firings without leaving any vertex in debt. Baker and Norine developed the
divisor theory behind this game, including linear equivalence, rank, and a Riemann--Roch
theorem~\cite{bakernorine2007}. The least chip count of a winning placement is the
\emph{divisorial gonality} $\gon(G)$. Restricting each vertex to at most one chip gives the
\emph{multiplicity-free gonality} $\mfgon(G)$, introduced by Dean, Everett, and Morrison,
who noted that $\gon(G) \le \mfgon(G)$~\cite{dem2023}.

For regular graphs, $\gon(G) = \mfgon(G)$ in valences 1 and 2 ($K_2$ and cycles). However,
Dean, Everett, and Morrison built simple and non-simple $r$-regular graphs with
$\gon(G) < \mfgon(G)$ for every $r \ge 4$. They left valence 3 open in Section~5.4
(Question~5.9 of the arXiv edition)~\cite{dem2023}: \emph{``Does there exist a $3$-regular
graph with $\gon(G) < \mfgon(G)$?''} Their genus-5 ``loop of loops'' $L_5$, a 3-regular multigraph, illustrates the subtlety:
while it has a positive-rank degree-$\gon(L_5)$ class with no multiplicity-free member, a
second class instead achieves $\gon(L_5) = \mfgon(L_5)$. We settle the question for finite simple connected 3-regular (cubic) graphs across every order
$n$. All six main results below are proved in the pure-core Lean~4 library
\texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45} with no Mathlib, no \texttt{sorry}, and only standard axioms.
An independent cross-family fidelity audit checked every statement
(Section~\ref{sec:trust-boundary}).

\begin{highlightbox}
\begin{theorem}[Minimal 12-Vertex Witness]\label{thm:witness-W}
  The finite simple graph $W_0$ on 12 vertices defined in Section~\ref{sec:defs}
  is connected and 3-regular, with divisorial gonality $\gon(W_0) = 4$ and
  multiplicity-free gonality $\mfgon(W_0) = 5$.
\end{theorem}
\end{highlightbox}

Because simple graphs are loopless multigraphs without repeated edges, $W_0$ answers the
question as posed. Extending its single diamond to $t + 1$ series diamonds covers every
order $n \equiv 0 \pmod{4}$ ($n \ge 12$); inserting $t$ diamonds into one edge of a
14-vertex seed $X_0$ covers every $n \equiv 2 \pmod{4}$ ($n \ge 14$).

\begin{highlightbox}
\begin{theorem}[Infinite Diamond-Chain Family $W_t$]\label{thm:family-W}
  For every natural number $t \ge 0$, the graph $W_t$ on $12 + 4t$ vertices
  is simple, connected, and 3-regular, with $\gon(W_t) = 4$ and $\mfgon(W_t) = 5$.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[Infinite Diamond-Chain Family $X_t$]\label{thm:family-X}
  For every natural number $t \ge 0$, the graph $X_t$ on $14 + 4t$ vertices
  is simple, connected, and 3-regular, with $\gon(X_t) = 4$ and $\mfgon(X_t) = 5$.
\end{theorem}
\end{highlightbox}

Below 12 vertices no gap occurs, making 12 the exact threshold. Theorem~\ref{thm:no-gap-below-12}
quantifies over all labelled graphs on $\{0, \dots, n - 1\}$ (proved in Lean via canonical
representatives).

\begin{highlightbox}
\begin{theorem}[No Gap Below 12 Vertices]\label{thm:no-gap-below-12}
  For every natural number $n < 12$ and every finite simple graph $G$ on vertex set
  $\{0, \dots, n - 1\}$, if $G$ is connected and 3-regular, then there exists a natural
  number $g \le 4$ such that $\gon(G) = g$ and $\mfgon(G) = g$.
\end{theorem}
\end{highlightbox}

Theorems~\ref{thm:family-W}--\ref{thm:no-gap-below-12} and the handshake identity
$3n = 2|E(G)|$ yield complete order characterizations.

\begin{highlightbox}
\begin{theorem}[Order Characterization for the $(4, 5)$ Gap]\label{thm:order-char-4-5}
  For every natural number $n$, there exists a finite simple connected 3-regular graph
  $G$ on $n$ vertices with $\gon(G) = 4$ and $\mfgon(G) = 5$ if and only if $n$ is even
  and $n \ge 12$.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{corollary}[Order Characterization for Any Cubic Gap]\label{cor:order-char-any-gap}
  For every natural number $n$, there exists a finite simple connected 3-regular graph
  $G$ on $n$ vertices admitting natural numbers $g$ and $m$ with $\gon(G) = g$,
  $\mfgon(G) = m$, and $g < m$ if and only if $n$ is even and $n \ge 12$.
\end{corollary}
\end{highlightbox}

\paragraph{Scope and multigraph extension.}
All six Lean theorems cover simple graphs. For loopless cubic multigraphs~\cite{dem2023},
an unformalized search in Section~\ref{sec:comp} checks all \val{multi_classes} connected
classes on at most 10 vertices (\val{multi_nonsimple} non-simple) with no gap.
Consequently, the order characterization extends to multigraphs below 12 by computation.
Table~\ref{tab:small-cubic}'s \val{census_classes} simple classes are likewise checked in
\texttt{compute.py}.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/discovery_architecture.png}
  \caption{Proof architecture for the six main results: (i)~the results, (ii)~the
    construction, fold move $S_3$, and harmonic contraction, and (iii)~the boundary between
    pure-core Lean~4 proofs, corroborating replay in \texttt{compute.py}, and open questions.}
  \label{fig:architecture}
\end{figure}

\paragraph{Proof roadmap.}
After the definitions in Section~\ref{sec:defs}, the proof proceeds in three stages. First,
Section~\ref{sec:upper} proves $\gon \le 4$ and $\mfgon \le 5$ for all $t \ge 0$ via
explicit subset firings linking a single \emph{fold class}. Second,
Sections~\ref{sec:chars}--\ref{sec:lower} prove $\gon \ge 4$ ($k \ge 3$) and
$\mfgon \ge 5$ ($k \ge 4$) using characters harmonic modulo $N = 4sk + c_0$ and window
contraction. Third, Sections~\ref{sec:base}--\ref{sec:completion} close short chains
($k \le 3$) and $n < 12$ by Dhar burning and assemble all six results.
Sections~\ref{sec:comp}--\ref{sec:data} cover \texttt{compute.py}, the Trust Boundary,
prior work, open questions, and data.

Theorem~\ref{thm:witness-W} can be checked directly in seconds using the code below (also
run in \texttt{compute.py}), which applies Dhar's burning test (Lemma~\ref{lem:dhar}) on
$W_0$. It confirms positive rank for $(2)+(8)+2(0)$ and $(2)+(3)+(5)+(8)+(11)$ while
refuting all \val{w0_eff3} effective degree-3 and \val{w0_mf4} 0/1 degree-4 divisors
(Section~\ref{sec:basic}).

\begin{ouropenbox}[htbp]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Instant Witness Check: exhaustive verification of Theorem~\ref{thm:witness-W}\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
E = [(0,3),(0,5),(3,5),(1,4),(1,7),(4,7),
     (1,5),(2,6),(2,7),(3,6),(4,6),(2,8),
     (8,9),(8,10),(9,10),(9,11),(10,11),(11,0)]
n = 12
N = [[v for e in E for u, v in (e, e[::-1])
      if u == i] for i in range(n)]
assert all(len(a) == 3 for a in N)
def reach(D, q):     # Dhar burning from q
    while D[q] == 0:
        B, S = {q}, [q]
        while S:
            for w in N[S.pop()]:
                b = sum(x in B for x in N[w])
                if w not in B and b > D[w]:
                    B.add(w); S.append(w)
        if len(B) == n: return False
        D = D[:]     # fire the unburnt set
        for v in range(n):
            out = sum((x in B) != (v in B) for x in N[v])
            D[v] += out if v in B else -out
    return True
def rank1(c):        # positive rank of sum of (v)
    D = [c.count(v) for v in range(n)]
    return all(reach(D, q) for q in range(n))
import itertools as it
C = it.combinations
R = it.combinations_with_replacement
assert rank1((0,0,2,8)) and rank1((2,3,5,8,11))
assert not any(map(rank1, R(range(n), 3)))
assert not any(map(rank1, C(range(n), 4)))
\end{Verbatim}
\end{ouropenbox}

\section{Definitions, Notation, and Setup}\label{sec:defs}
All definitions below match \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}Defs} (identical to the frozen
\texttt{Spec.lean}), with $V(G) = \{0, 1, \dots, n - 1\}$ (\texttt{Fin n}).

\begin{definition}[Simple Cubic Connected Graphs]\label{def:simple-cubic}
  A \emph{finite simple graph} $G$ of order $n \in \mathbb{N}$ consists of a symmetric,
  irreflexive Boolean adjacency relation $\mathrm{adj}_G : V(G) \times V(G) \to \{\mathrm{false}, \mathrm{true}\}$.
  The degree of $v \in V(G)$ is $\deg_G(v) = |\{u \in V(G) : \mathrm{adj}_G(v, u)\}|$.
  The graph $G$ is \emph{3-regular} (or \emph{cubic}) if $\deg_G(v) = 3$ for every
  $v \in V(G)$, and \emph{connected} if $n > 0$ and every pair $u, v \in V(G)$ is
  connected by a finite path of adjacent vertices.
\end{definition}

\begin{definition}[Divisors, Linear Equivalence, and Gonalities]\label{def:gon}
  A \emph{divisor} on $G$ is a function $D : V(G) \to \mathbb{Z}$, with \emph{degree}
  $\deg(D) = \sum_{v \in V(G)} D(v)$. We write $(v)$ for the single-chip indicator
  divisor at vertex $v$. A divisor $D$ is \emph{effective} if $D(v) \ge 0$ for every
  $v \in V(G)$, and \emph{multiplicity-free} (or $0/1$) if $D(v) \in \{0, 1\}$ for
  every $v \in V(G)$. The \emph{graph Laplacian} acts on any integer firing script
  $f : V(G) \to \mathbb{Z}$ by
  \[
    (Lf)(v) = \sum_{u \sim v} \bigl(f(v) - f(u)\bigr).
  \]
  Two divisors $D, D'$ are \emph{linearly equivalent}, written $D \sim D'$, if there
  exists $f : V(G) \to \mathbb{Z}$ such that $D'(v) = D(v) - (Lf)(v)$ for every
  $v \in V(G)$. Firing a vertex subset $S \subseteq V(G)$ corresponds to choosing $f$ as
  the indicator function $\mathbf{1}_S$. A divisor $D$ has \emph{positive rank}
  (Baker--Norine rank $r(D) \ge 1$~\cite{bakernorine2007}) if for every $v \in V(G)$
  there exists an effective divisor $D' \sim D$ with $D'(v) \ge 1$.
  \begin{itemize}
    \item The \emph{divisorial gonality} $\gon(G) = g$ holds when there exists an
      effective positive-rank divisor of degree $g$, and every effective positive-rank
      divisor has degree at least $g$.
    \item The \emph{multiplicity-free gonality} $\mfgon(G) = m$ holds when there exists
      a multiplicity-free positive-rank divisor of degree $m$, and every
      multiplicity-free positive-rank divisor has degree at least $m$.
  \end{itemize}
\end{definition}

By Baker and Norine~\cite[Section~1.6, Remark~1.10]{bakernorine2007}, $r(D) \ge 1$ is
equivalent to the positive-rank condition above. In Lean, $\gon(G) = g$ and $\mfgon(G) = m$
are \texttt{HasGon G g} and \texttt{HasMfGon G m}; each is unique
(\texttt{Has\penalty5000{}Gon.\allowbreak{}unique}, \texttt{Has\penalty5000{}Mf\penalty5000{}Gon.\allowbreak{}unique}) and matches~\cite[Section~2]{dem2023}.

\begin{definition}[Diamond-Chain Construction]\label{def:diamond-chain}
  Let $H$ be a simple \emph{core graph} on vertex set $\{0, \dots, b - 1\}$ with two
  distinct \emph{port vertices} $p, q \in \{0, \dots, b - 1\}$ of degree 2 in $H$
  (while every vertex in $\{0, \dots, b - 1\} \backslash \{p, q\}$ has degree 3 in $H$).
  For any integer $k \ge 0$, the \emph{$k$-diamond chain graph} on $n = b + 4k$
  vertices attaches $k$ copies of $K_4 - e$ in series from $p$ to $q$:
  \begin{itemize}
    \item If $k = 0$, adjoin the single direct edge $p\text{--}q$.
    \item If $k \ge 1$, adjoin $4k$ chain vertices partitioned into $k$ diamonds; for
      each $0 \le i < k$, diamond $i$ has vertices
      \[
        a_i = b + 4i,\quad x_i = b + 4i + 1,\quad y_i = b + 4i + 2,\quad b_i = b + 4i + 3,
      \]
      with internal edges $a_i x_i$, $a_i y_i$, $x_i y_i$, $x_i b_i$, $y_i b_i$,
      connector edges $b_i a_{i+1}$ for $0 \le i < k - 1$, and port edges $p a_0$ and
      $b_{k-1} q$.
  \end{itemize}
\end{definition}

We use two cores $H_W$ and $H_X$ (Figure~\ref{fig:families}A), matching
\texttt{coreWRaw}, \texttt{coreXRaw}, \texttt{graphW}, and \texttt{graphX} in
\texttt{Defs.lean}.
\textbf{Family $W_t$ ($n = 12 + 4t$, $t \ge 0$, $k = t + 1$).}
The \val{core_w_order}-vertex core $H_W$ on $\{0, \dots, 7\}$ has ports $p = 2$, $q = 0$,
and \val{core_w_edges} edges $0\text{--}3$, $0\text{--}5$, $3\text{--}5$, $1\text{--}4$,
$1\text{--}7$, $4\text{--}7$, $1\text{--}5$, $2\text{--}6$, $2\text{--}7$, $3\text{--}6$,
$4\text{--}6$. In particular, $W_0$ has \val{w0_order} vertices and \val{w0_edges} edges.
\textbf{Family $X_t$ ($n = 14 + 4t$, $t \ge 0$, $k = t$).}
The \val{core_x_order}-vertex core $H_X$ on $\{0, \dots, 13\}$ has ports $p = 2$, $q = 13$,
and \val{core_x_edges} edges $0\text{--}6$, $1\text{--}7$, $2\text{--}7$, $3\text{--}8$,
$4\text{--}8$, $5\text{--}8$, $3\text{--}9$, $4\text{--}9$, $5\text{--}9$, $1\text{--}10$,
$3\text{--}10$, $4\text{--}10$, $0\text{--}11$, $1\text{--}11$, $7\text{--}11$,
$2\text{--}12$, $5\text{--}12$, $6\text{--}12$, $0\text{--}13$, $6\text{--}13$. At $t = 0$,
edge $2\text{--}13$ yields $X_0$ with \val{x0_order} vertices and \val{x0_edges} edges.
Vertices $3$ and $4$ are twins with neighborhood $\{8, 9, 10\}$. For $k \ge 1$, $V(G)$
partitions into \emph{diamond interiors} $\{x_j, y_j\}$ ($0 \le j < k$), \emph{connector
pairs} $Y_i = \{b_i, a_{i+1}\}$ ($0 \le i < k - 1$), and the \emph{terminal region}
$T_0 = H \cup \{a_0, b_{k-1}\}$. We set $X_j = (x_j) + (y_j)$, $b_{-1} := p$, and $a_k := q$.

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/graph_families.png}
  \caption{Core structures and degree-5 multiplicity-free margin.
    (A)~Cores $H_W$ and $H_X$ as in \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}Defs}, showing ports
    $(p, q)$, anchors $v^*$, and twins $\{3, 4\}$.
    (B)~Exact counts of positive-rank 0/1 degree-5 divisors on $W_t$ and $X_t$ for
    $t \le \val{fig_t_max}$, read from \texttt{compute.py}.}
  \label{fig:families}
\end{figure}

\paragraph{Simple graphs versus multigraphs.}
Dean, Everett, and Morrison work over finite loopless multigraphs~\cite{dem2023}. Our Lean
theorems cover simple graphs, which affects only the non-existence side. For simple cubic
graphs below 12, $3n = 2|E|$ and simplicity give $n \in \{4, 6, 8, 10\}$. These orders
contain $K_4$ ($\gon = \val{gon_K4}$), $K_{3,3}$ ($\val{gon_K33}$) and the prism
($\val{gon_prism}$), \val{classes_n8} graphs at $n = 8$ (cube: $\val{gon_cube}$), and
\val{classes_n10} at $n = 10$ (Petersen: $\val{gon_petersen}$), all with
$\gon = \mfgon \le 4$. By contrast, $L_5$~\cite{dem2023} is non-simple, with
\val{l5_order} vertices, \val{l5_edges} edges (four double edges linked in a cycle by single edges),
and genus \val{l5_genus}. Section~\ref{sec:comp} checks all loopless cubic multigraphs
below 12.

\subsection{Basic Facts and Dhar's Burning Test}\label{sec:basic}
Five standard facts hold in Lean.
(B1)~$D \sim D' \Rightarrow \deg(D) = \deg(D')$ (\texttt{Lin\penalty5000{}Equiv.\allowbreak{}div\penalty5000{}Deg\_\allowbreak{}eq}).
(B2)~$D \sim D'$ preserves positive rank (\texttt{Lin\penalty5000{}Equiv.\allowbreak{}has\penalty5000{}Pos\penalty5000{}Rank\_\allowbreak{}iff}).
(B3)~Adding an effective divisor preserves positive rank (\texttt{Has\penalty5000{}Pos\penalty5000{}Rank.\allowbreak{}add\_\allowbreak{}effective}).
(B4)~Firing any subset $S \subseteq V(G)$ produces $D - L\mathbf{1}_S \sim D$
(\texttt{lin\penalty5000{}Equiv\_\allowbreak{}fire\penalty5000{}Subset}).
(B5)~Both $\gon$ and $\mfgon$ are relabeling-invariant (\texttt{iso\_hasGon},
\texttt{iso\_\allowbreak{}has\penalty5000{}Mf\penalty5000{}Gon}).
By~(B3), $\gon(G) \ge g$ follows once no effective degree-$(g - 1)$ divisor has positive
rank. Similarly, $\mfgon(G) \ge m$ follows for $m \le n + 1$ once no 0/1 degree-$(m - 1)$
divisor has positive rank. The next lemma is the half of reduced-divisor theory that rules
out positive rank.

\begin{lemma}[Dhar's Burning Test]\label{lem:dhar}
  Let $G$ be a finite simple graph, let $q \in V(G)$, and let $D$ be a divisor on $G$ with
  $D(q) = 0$. Suppose every nonempty set $S \subseteq V(G) \backslash \{q\}$ contains a
  vertex $v$ with $D(v) < \mathrm{out}_S(v)$, where $\mathrm{out}_S(v)$ is the number of
  neighbors of $v$ outside $S$. Then $D$ does not have positive rank.
\end{lemma}

\begin{proof}
  Suppose $D' = D - Lf$ is effective with $D'(q) \ge 1$. Since $D(q) = 0$, we have
  $(Lf)(q) \le -1$, so $q$ lies outside the nonempty set $S$ where $f$ attains its maximum
  $M$. Picking $v \in S$ with $D(v) < \mathrm{out}_S(v)$ gives $(Lf)(v) \ge
  \mathrm{out}_S(v)$ and hence $D'(v) \le D(v) - \mathrm{out}_S(v) < 0$, a contradiction.
\end{proof}

In Lean, Lemma~\ref{lem:dhar} is \texttt{not\_\allowbreak{}pos\penalty5000{}Rank\_\allowbreak{}of\_\allowbreak{}q\penalty5000{}Reduced}, which assumes only
$D(q) = 0$ and the subset inequality, with no effectivity hypothesis, and concludes only
that $D$ lacks positive rank. Baker and Norine~\cite[Proposition~3.1]{bakernorine2007}
additionally require $D(v) \ge 0$ for $v \ne q$ to call $D$ \emph{$q$-reduced} and prove
uniqueness per class. Both readings ($q$-reduced and rank $0$) are guaranteed only for
divisors effective off $q$, since $D(q) = 0$ then makes $D$ itself effective. Without
effectivity off $q$, the first reading always fails and the second can fail: on the single
edge $qv$, $D(q) = 0$ and $D(v) = -1$ satisfies the subset inequality yet has rank $-1$.
Every divisor tested in Section~\ref{sec:base} and \texttt{compute.py} is effective.

For effective input, Dhar's burning procedure~\cite[Section~2]{dhar1999} tests the
hypothesis. Ignite $q$ and burn any vertex whose burnt neighbors exceed its chips; under
height $\deg(v) - 1 - D(v)$, Dhar's test matches $D(v) < \mathrm{out}_S(v)$. If all
vertices burn, $D$ is $q$-reduced; otherwise the unburnt set fires legally by~(B4). On a
finite simple connected graph, iterating reaches $q$ or halts at the $q$-reduced divisor
(Proposition~3.1 of~\cite{bakernorine2007} also requires connectedness). Connectedness is
needed here though not in Lemma~\ref{lem:dhar}: on two disjoint edges with $D = 0$, the
other edge never burns and firing it changes nothing. Lean replays this soundly via
\texttt{dharReachQ} and \texttt{killAnyRoot}.

\section{Proof of the Main Results}\label{sec:proofs}

\subsection{Fold Classes and Uniform Upper Bounds \texorpdfstring{($t \ge 0$)}{(all chain lengths)}}\label{sec:upper}

\paragraph{Generic chain fold class ($k \ge 1$).}
For a core $H$ with ports $p, q$ and $k \ge 1$ diamonds, set $b_{-1} := p$, $a_k := q$, and
define $2k + 1$ effective degree-4 chain divisors:
$D_X(i) = X_i + 2(b_{k-1-i})$ ($0 \le i < k$) and
$D_Y(i) = (b_{i-1}) + (a_i) + 2(a_{k-i})$ ($0 \le i \le k$).
Assign cyclic positions $\mathrm{pos}(v) = 0$ on $H$, $\mathrm{pos}(a_i) = 4i + 1$,
$\mathrm{pos}(x_i) = \mathrm{pos}(y_i) = 4i + 2$, and $\mathrm{pos}(b_i) = 4i + 3$. Firing
a subset defined on $\mathrm{pos}$ moves chips only across its interval endpoints.

\begin{lemma}[Chain Fold Class]\label{lem:fold}
  Let $H$ be a simple graph on $\{0, \dots, b - 1\}$ with two distinct vertices $p$ and
  $q$, let $k \ge 1$, and let $G$ be the graph on $b + 4k$ vertices obtained from $H$ by
  attaching $k$ diamonds in series from $p$ to $q$ as in
  Definition~\ref{def:diamond-chain}, with no degree condition on $H$. Then $D_Y(0) \sim
  D_X(i)$ for every $0 \le i < k$, and $D_Y(0) \sim D_Y(j)$ for every $0 \le j \le k$.
\end{lemma}

\begin{proof}
  Four subset-firing families connect all $2k + 1$ divisors by~(B4), with $j = k - 1 - i$.
  (1)~\textbf{Move $S_1$ ($D_X(i) \sim D_Y(k - i)$).} Firing the cyclic interval
  $[4i + 2, 4j + 3]$ (wrapping through $0$ if $j < i$) cuts $x_i a_i, y_i a_i, b_j a_{j+1}$,
  giving $D_Y(k - i)$.
  (2)~\textbf{Move $S_2$ ($D_Y(k - i) \sim D_Y(i)$).} For $k - i \ne i$, firing
  $[4i + 1, 4j + 3]$ cuts $a_i b_{i-1}, b_j a_{j+1}$, giving $D_Y(i)$.
  (3)~\textbf{Move $S_3$ ($D_X(i) \sim D_X(j)$ for $i < j$).} Together, $S_1$ and $S_2$
  leave $\lfloor k/2 \rfloor + 1$ components. Firing $\{\mathrm{pos} \le 4i + 2\} \cup
  \{\mathrm{pos} \ge 4j + 3\}$ cuts $x_i b_i, y_i b_i, b_j x_j, b_j y_j$, mapping
  $X_i + 2(b_j)$ to $D_X(j)$. The chain $D_X(i) \sim D_X(j) \sim D_Y(i + 1) \sim
  D_X(i + 1)$ links all $2k + 1$ divisors.
  (4)~\textbf{Move $S_4$ ($D_Y(k) \sim D_Y(0)$).} Firing $\mathrm{pos} \ge 1$ maps
  $(b_{k-1}) + (q) + 2(a_0)$ to $(p) + (a_0) + 2(q)$.
\end{proof}

\paragraph{Structure and upper bounds for $W_t$ and $X_t$.}
Lemma~\ref{lem:fold} (\texttt{chain\_\allowbreak{}fold\_\allowbreak{}all\_\allowbreak{}equiv}) covers both ports and every chain
vertex. For every $t \ge 0$, $W_t$ and $X_t$ are simple, connected, and 3-regular
(\texttt{graph\penalty5000{}W\_\allowbreak{}is\penalty5000{}Cubic}, \texttt{graph\penalty5000{}W\_\allowbreak{}is\penalty5000{}Connected}, \texttt{graph\penalty5000{}X\_\allowbreak{}is\penalty5000{}Cubic},
\texttt{graph\penalty5000{}X\_\allowbreak{}is\penalty5000{}Connected}): every vertex has degree 3 by Definition~\ref{def:diamond-chain},
both cores are connected, and their ports are non-adjacent. Subsets $A$ or
$A \cup \text{chain}$ ($A \subseteq H$) yield $t$-independent core moves proving
$\gon \le 4$ and $\mfgon \le 5$ (\texttt{graph\penalty5000{}W\_\allowbreak{}mfgon\_\allowbreak{}le\_\allowbreak{}5}, \texttt{graph\penalty5000{}X\_\allowbreak{}mfgon\_\allowbreak{}le\_\allowbreak{}5}).

On $W_t$ ($k = t + 1 \ge 1$), three core moves extend $D_Y(0) = (2) + (8) + 2(0)$ with
$C := \text{chain}$. Specifically, $D_Y(0) \xrightarrow{C\cup\{0\}} 2(2)+(3)+(5) = E_1$ and
$3(4)+(6) = E_3 \xrightarrow{\{4\}} (1)+2(6)+(7) = E_2 \xrightarrow{\{1,4,6,7\}} E_1$.
The $2t + 6$ listed members (\val{w0_fold_size} on $W_0$) cover $V(W_t)$, giving
$\gon(W_t) \le 4$. Adding $(0)$ to $D_Y(0)$ by~(B3) and firing $\{0\}$ moves its 3 chips
to $3, 5, b_t = 8 + 4t + 3$. This gives the 0/1 witness
$(2) + (3) + (5) + (8) + (8 + 4t + 3)$ and $\mfgon(W_t) \le 5$.

On $X_t$ ($k = t \ge 1$), set $C_1 = C \cup \{13\}$, $C_2 = C_1 \cup \{0,2,6\}$,
$C_3 = C_2 \cup \{7,11,12\}$, $C_4 = C_3 \cup \{1\}$, and $C_5 = C_4 \cup \{5\}$. Five
$t$-independent core moves extend $D_Y(0) = (2) + (14) + 2(13)$:
$D_Y(0) \xrightarrow{C_1} (0)+2(2)+(6) = M_0 \xrightarrow{C_2} (7)+(11)+2(12) = M_1
\xrightarrow{C_3} 2(1)+(5)+(12) = M_2 \xrightarrow{C_4} (1)+2(5)+(10) = M_3
\xrightarrow{C_5} (8)+(9)+2(10) = M_4$.
Furthermore, $3(3)+(10) \xrightarrow{\{3\}} M_4 \xleftarrow{\{4\}} 3(4)+(10)$. With the
$2k + 1$ chain divisors, these $2t + 8$ members cover $V(X_t)$, giving $\gon(X_t) \le 4$.
For $t = 0$, the same moves without $C$, plus $(2) + 3(13) \xrightarrow{\{13\}} M_0$, give
\val{x0_fold_size} members covering $V(X_0)$. Adding $(2)$ to $M_0$ and firing $\{2\}$
yields the 0/1 witness $(0) + (6) + (7) + (12) + (14)$ ($t \ge 1$) or
$(0) + (6) + (7) + (12) + (13)$ ($t = 0$), proving $\mfgon(X_t) \le 5$.

\subsection{Harmonic Characters and Window Contraction}\label{sec:chars}
A function $h : V(G) \to \mathbb{Z}$ is \emph{harmonic modulo $M$} if $M \mid (Lh)(v)$ for
every $v \in V(G)$; write $h(D) := \sum_v D(v) h(v)$.

\begin{lemma}[Character Invariance]\label{lem:char}
  Let $G$ be a finite simple graph, let $M$ be an integer, and let $h : V(G) \to
  \mathbb{Z}$ be harmonic modulo $M$. If $D \sim D'$, then $M$ divides $h(D) - h(D')$.
\end{lemma}

\begin{proof}
  For $D' = D - Lf$, symmetry of $L$ gives $h(D) - h(D') = \sum_v f(v)(Lh)(v)$, a multiple of $M$.
\end{proof}

Lemma~\ref{lem:char} is \texttt{harmonic\_\allowbreak{}char\_\allowbreak{}invariant}. Define the chain coordinate
$C(v) = 0$ on $H$, $C(a_i) = 4i + 2$, $C(x_i) = C(y_i) = 4i + 3$, and $C(b_i) = 4i + 4$,
with $C(D) = \sum_v D(v) C(v)$.

\begin{definition}[Chain Character Data]\label{def:spec}
  Let $H$ be a simple graph on $\{0, \dots, b - 1\}$ with distinct ports $p, q$, and for
  $k \ge 1$ let $G_k$ be the graph obtained by attaching $k$ diamonds from $p$ to $q$ as in
  Definition~\ref{def:diamond-chain}, with no degree condition on $H$. \emph{Chain character data} for $H$ (the Lean
  structure \texttt{Chain\penalty5000{}Char\penalty5000{}Spec}) consist of an anchor $v^* \in H$, integers $s$ and
  $c_0$, and a core potential $H_v : H \to \mathbb{Z}$ such that:
  \begin{enumerate}
    \item $s > 0$, $2s < c_0 < 6s$, and $4s \nmid c_0$;
    \item $H_v(p) = 0$, $H_v(q) = 2s - c_0$, and $-c_0 < H_v(u) \le 0$ for every $u \in H$;
    \item the residues $c_0 m \bmod s$ for $-3 \le m \le 3$ are pairwise distinct;
    \item $p$ and $q$ are not adjacent in $H$, and $p$ has degree 3 in $G_k$ for every
      $k \ge 1$;
    \item for every $k \ge 1$, with $N = 4sk + c_0$, the function $g$ on $G_k$ given by
      $g(p) = 0$, $g(v) = N + H_v(v)$ for $v \in H \backslash \{p\}$, and $g(v) = s\,C(v)$
      for $v \notin H$ satisfies $(Lg)(p) = -2N$, $(Lg)(v) = N$ for every core vertex $v$
      adjacent to $p$, and $(Lg)(v) = 0$ for every other core vertex $v$.
  \end{enumerate}
\end{definition}

On any $k$-diamond chain ($k \ge 1$), four character families are harmonic modulo their
stated moduli.
(1)~\textbf{Diamond characters} $J_j \pmod{4}$ ($0 \le j < k$) have $J_j(x_j) = 1$,
$J_j(y_j) = -1$, and $0$ elsewhere.
(2)~\textbf{Connector characters} are $K_i = J_i + J_{i+1} + 4\mathbf{1}_{\{b_i, a_{i+1}\}}
\pmod{8}$ for $0 \le i < k - 1$.
(3)~\textbf{Circulation character} $g \pmod{N}$ ($N = 4sk + c_0$) comes from
Definition~\ref{def:spec}(5). It satisfies $(Lg)(v) = 0$ on the chain and
$g(v) \equiv s\,C(v) + H_v(v) \pmod{N}$ ($H_v = 0$ off $H$).
(4)~\textbf{Parity-lift character} $G_1(v) = 4g(v) + N\,j_0(v) +
4N\,\mathbf{1}_{\{p, a_0, x_0\}}(v) \pmod{8N}$ ($k \ge 2$) uses $j_0(x_0) = 1$,
$j_0(y_0) = 3$, and $0$ elsewhere. It satisfies $(LG_1)(v) \in \{0, \pm 8N\}$ everywhere
(\texttt{spec\penalty5000{}G1\_\allowbreak{}harmonic}).

The core potential arises in two normalizations. Solving the rational system
$L_H x = 2\bigl((p) - (q)\bigr)$ with $x(p) = 0$ fixes $s$ as the least common denominator
of $x$. Clearing denominators yields the integer vector $H_v = s\,x$, satisfying
$L_H H_v = 2s\bigl((p) - (q)\bigr)$ and $c_0 = 2s - H_v(q)$. In particular,
$(L_H H_v)(p) = 2s$ equals \val{lapW_p} on $H_W$ and \val{lapX_p} on $H_X$. This yields
valid chain character data (\texttt{specW}, \texttt{specX}).
For \textbf{$W_t$ ($k = t + 1$)}, $s = \val{sW}$, $c_0 = \val{c0W}$,
$N_W(k) = \val{fourSW}k + \val{c0W}$, and $v^* = 4$. Its core potential is
$H_v^{(W)} = (-\val{hvW0},\allowbreak -\val{hvW1},\allowbreak 0,\allowbreak -\val{hvW3},\allowbreak -\val{hvW4},\allowbreak -\val{hvW5},\allowbreak -\val{hvW6},\allowbreak -\val{hvW7})$.
For \textbf{$X_t$ ($k = t \ge 1$)}, $s = \val{sX}$, $c_0 = \val{c0X}$,
$N_X(k) = \val{fourSX}k + \val{c0X}$, and $v^* = 1$. Its core potential is
$H_v^{(X)} = (-\val{hvX0},\allowbreak -\val{hvX1},\allowbreak 0,\allowbreak -\val{hvX3},\allowbreak -\val{hvX4},\allowbreak -\val{hvX5},\allowbreak -\val{hvX6},\allowbreak -\val{hvX7},\allowbreak -\val{hvX8},\allowbreak -\val{hvX9},\allowbreak -\val{hvX10},\allowbreak -\val{hvX11},\allowbreak -\val{hvX12},\allowbreak -\val{hvX13})$.
In addition, the twin character $h_a(3) = 1$, $h_a(4) = 2$ ($0$ elsewhere) is harmonic
modulo 3 for all $t \ge 0$. Condition~(3) holds because $s > 6$ and
$\val{c0W} \equiv \val{c0W_mod_s} \pmod{\val{sW}}$ and
$\val{c0X} \equiv \val{c0X_mod_s} \pmod{\val{sX}}$ are coprime to $s$.

Define the shifted representative $\tilde{g}(b_{k-1}) = -c_0$ and
$\tilde{g}(v) = s\,C(v) + H_v(v)$ elsewhere; since $4sk \equiv -c_0 \pmod{N}$,
$\tilde{g} \equiv g \pmod{N}$ everywhere. On $H$, $\tilde{g}(v) \in (-c_0, 0]$, and on
$T_0$, $\tilde{g}(v) \in [-c_0, 2s]$ (width $c_0 + 2s < 8s$). On $Y_i$,
$\tilde{g}(v) \in \{s(4i + 4), s(4i + 6)\}$ (width $2s$), while $\tilde{g}(X_j) = 2s(4j + 3)$
rises by $8s$ per diamond.

\paragraph{Comparison, separation, and window contraction.}
Given chain character data with $k \ge 1$, four arithmetic facts follow.
(1)~\textbf{Comparison (\texttt{spec\_\allowbreak{}comparison}).} If $E \sim E'$ are effective of degree
at most 4, then $-4c_0 < s\,C(E) + H_v(E) \le 16sk$. Lemma~\ref{lem:char} gives a unique
$m$ ($|m| \le 3$) with $s\bigl(C(E) - C(E')\bigr) + \bigl(H_v(E) - H_v(E')\bigr) = mN$,
so $H_v(E) - H_v(E') \equiv c_0 m \pmod{s}$. By Definition~\ref{def:spec}(3), the core
chips fix $m$ and thus $C(E) - C(E')$ linearly in $k$.
(2)~\textbf{Separation (\texttt{spec\_\allowbreak{}separation}).} For $0 < d < k$, $0 < 8sd < 2N$ and
$4s \nmid c_0$ imply $N \nmid 8sd$. Since $\tilde{g}(X_j) - \tilde{g}(X_{j'}) = 8s(j - j')$,
$X_j + R \sim X_{j'} + R$ forces $j = j'$.
(3)~\textbf{Two-step contraction (\texttt{two\_\allowbreak{}step\_\allowbreak{}window\_\allowbreak{}absurd}).} Suppose
$u_0, u_1 \in [\mathrm{lo}, \mathrm{hi}]$ with $\mathrm{hi} - \mathrm{lo} < 8s$ and
$8s + (\mathrm{hi} - \mathrm{lo}) < N$. Then $0 < 8s + u_1 - u_0 < N$, so
$N \nmid (8s + u_1 - u_0)$.
(4)~\textbf{Three-step contraction (\texttt{three\_\allowbreak{}step\_\allowbreak{}window\_\allowbreak{}absurd}).} Suppose
$u_0, u_1, u_2 \in [\mathrm{lo}, \mathrm{hi}]$ with $\mathrm{hi} - \mathrm{lo} < 16s$ and
$8s + (\mathrm{hi} - \mathrm{lo}) < N$. Then $N$ cannot divide both $8s + u_1 - u_0$ and
$8s + u_2 - u_1$. Both lie in $(-N, N)$, and vanishing forces
$u_0 - u_2 = 16s > \mathrm{hi} - \mathrm{lo}$.

\subsection{Lower Bounds for Long Chains \texorpdfstring{($k \ge 3$ and $k \ge 4$)}{(long chains)}}\label{sec:lower}
Let $G$ be a $k$-diamond chain whose core carries chain character data (such as $W_t$ with
$k = t + 1$ or $X_t$ with $k = t$). Call diamond $j$ \emph{special} for $D$ if
$4 \nmid J_j(D)$. For non-special $j$, any effective $E \sim D$ with a chip on $x_j$
satisfies $E(x_j) \equiv E(y_j) \pmod{4}$ and $E(x_j) \ge 1$.

\begin{proposition}[Gonality Lower Bound]\label{prop:gon-lower}
  Let $H$ be a simple graph on $\{0, \dots, b - 1\}$ with two distinct vertices $p$ and
  $q$ that carries chain character data (Definition~\ref{def:spec}), with no degree
  condition on $H$, and let $G$ be obtained from $H$ by attaching $k \ge 3$ diamonds from
  $p$ to $q$. Then every effective divisor of positive rank on $G$ has degree at least 4.
\end{proposition}

\begin{proof}
  By~(B3) it suffices to rule out an effective positive-rank divisor $D$ of degree 3. Each
  special diamond needs an interior chip in every equivalent effective divisor. Positive
  rank at $v^* \in H$ leaves two other chips, so at most two diamonds are special
  (\texttt{h\penalty5000{}At\penalty5000{}Most\penalty5000{}Two\penalty5000{}Spec} in \texttt{Chain\penalty5000{}Lower.lean}). Because $k \ge 3$, some diamond $j$
  is non-special; its member through $x_j$ uses $X_j$, leaving one chip for special
  diamonds. At most one diamond $j_0$ is special, with $J_{j_0} \equiv \pm 1 \pmod{4}$.
  In that case, two non-special indices $j \ne j'$ give $X_j + (w) \sim X_{j'} + (w)$ with
  the same $w \in \{x_{j_0}, y_{j_0}\}$, contradicting Separation. Every $J_j(D) \equiv 0 \pmod{4}$,
  so the member through $x_j$ has the form $X_j + (z_j)$ with $z_j$ off the interiors.
  Invariance of $K_i(X_j + (z_j)) \equiv 4\mathbf{1}_{z_j \in Y_i} \pmod{8}$ forces all
  $z_j$ into one $Y_{i_0}$ (width $2s$) or $T_0$ (width $c_0 + 2s < 8s$). Comparing
  $j = 0, 1$ gives $N \mid (8s + \tilde{g}(z_1) - \tilde{g}(z_0))$, while $k \ge 3$ gives
  $8s + (c_0 + 2s) < 12s + c_0 \le N$, contradicting two-step contraction.
\end{proof}

\paragraph{Multiplicity-free lower bound ($k \ge 4$).}
Proposition~\ref{prop:gon-lower} is \texttt{spec\_\allowbreak{}gon\_\allowbreak{}ge\_\allowbreak{}4}. For $k \ge 4$, every 0/1
positive-rank divisor on $W_t$ or $X_t$ has degree at least 5
(\texttt{spec\_\allowbreak{}mfgon\_\allowbreak{}ge\_\allowbreak{}5}), proved from chain character data plus a finite residue
certificate (\texttt{Chain\penalty5000{}Lower\penalty5000{}Cert}) encoding Steps~4(b) and~5 and a core character
harmonic modulo 3. Lean checks both certificates; \texttt{compute.py} recomputes them.

\begin{proof}[Proof for $k \ge 4$]
  Let $D$ be effective of degree 4 with positive rank. Five steps show $D \sim F$ and that
  $F$ has no 0/1 member, giving $\mfgon \ge 5$ by Section~\ref{sec:basic}.

  \textbf{Step 1 ($J_j(D) \equiv 0 \pmod{4}$; \texttt{spec\_\allowbreak{}step1\_\allowbreak{}J\_\allowbreak{}zero}).}
  Four special diamonds leave no chip for $H$. Three leave a non-special $j$ ($k \ge 4$)
  whose member through $x_j$ needs 5 chips. Two special diamonds give
  $X_j + (u) + (u') \sim X_{j'} + (u) + (u')$ for non-special $j \ne j'$, contradicting
  Separation. One special $j_0$ with $J_{j_0} \equiv 2 \pmod{4}$ forces two of three
  non-special indices to share $2(x_{j_0})$ or $2(y_{j_0})$, contradicting Separation. If
  $J_{j_0} \equiv \pm 1 \pmod{4}$, removing $j_0$ from $\{0, 1, 2, 3\}$ leaves consecutive
  non-special $j, j + 1$. Their members $X_j + (w) + (z_j)$ and $X_{j+1} + (w) + (z_{j+1})$
  put $z_j, z_{j+1}$ in one $Y_i$ or in $T_0$, contradicting two-step contraction.

  \textbf{Step 2 (Shapes at $x_j$; \texttt{deg4\_\allowbreak{}shape\_\allowbreak{}at\_\allowbreak{}x}).}
  With $J \equiv 0 \pmod{4}$, any effective degree-4 member through $x_j$ is $4(x_j)$,
  $X_j + X_\ell$ (possibly $2X_j$), or $X_j + (z_1) + (z_2)$ with $z_1, z_2$ off interiors.

  \textbf{Step 3 ($K_i(D) \equiv 0 \pmod{8}$; \texttt{spec\_\allowbreak{}step3\_\allowbreak{}K\_\allowbreak{}zero}).}
  On $X_j + (z_1) + (z_2)$, $K_i \equiv 4 \pmod{8}$ exactly when one of $z_1, z_2$ lies in
  $Y_i$. Meanwhile, $X_j + X_\ell$ has $K_i \equiv 0$, and $4(x_j)$ has $K_i \equiv 4$ only
  for $i \in \{j - 1, j\}$. At most 2 indices satisfy $K_i \equiv 4$. If two indices
  $i_1 < i_2$ do, $4(x_j)$ occurs only when $i_2 = i_1 + 1 = j$. This leaves an adjacent
  pair $j, j + 1$ ($k \ge 4$) with chips in $Y_{i_1}, Y_{i_2}$ (width $4s$, $8s + 4s < N$),
  contradicting two-step contraction. If one index $i_1$ does, $4(x_j)$ occurs only at
  $j = 0$ ($i_1 = 0$) or $j = k - 1$ ($i_1 = k - 2$). This leaves 3 consecutive indices
  with chips in $Y_{i_1}$ and $T_0$ (width $c_0 + 4s < 10s$,
  $8s + (c_0 + 4s) < 16s + c_0 \le N$), contradicting three-step contraction. Every
  $K_i(D) \equiv 0 \pmod{8}$, ruling out $4(x_j)$.

  \textbf{Step 4(a) (An $H$-free member; \texttt{spec\_\allowbreak{}step4a\_\allowbreak{}Hfree}).}
  Call a divisor \emph{$H$-free} if it has no chip on $H$. Suppose no $j \in \{0, 1, 2\}$
  had an $H$-free member through $x_j$. Each $E_j = X_j + (w_1) + (w_2)$ would place one
  chip in $H$ and ($K \equiv 0$) one in $T_0$, giving
  $u_j = \tilde{g}(w_1) + \tilde{g}(w_2) \in [-2c_0, 2s]$ (width $2c_0 + 2s < 14s$).
  Because $c_0 < 6s$ and $k \ge 4$, $8s + (2c_0 + 2s) = 10s + 2c_0 < 16s + c_0 \le N$
  contradicts three-step contraction across $j = 0, 1, 2$. Some $j \in \{0, 1, 2\}$ admits
  an $H$-free member $M = X_j + (z_1) + (z_2)$.

  \textbf{Step 4(b) (Fold uniqueness; \texttt{spec\_\allowbreak{}step4\_\allowbreak{}fold\_\allowbreak{}unique}).}
  For $H$-free $M$, $H_v(M) = 0$ and $10 \le C(M) \le 16k - 2$. Let $E_{v^*} \sim D$ cover
  $v^* \in H$ ($4$ on $W_t$, $1$ on $X_t$). With $J \equiv K \equiv 0$, $E_{v^*}$ pairs two
  chips in $X_\ell$ or $Y_i$ with $w \in T_0$, or places all 3 remaining chips in $T_0$.
  Comparison yields $H_v(E_{v^*}) \equiv c_0 m \pmod{s}$ ($|m| \le 3$). No paired shape
  solves this congruence. Among the \val{s4b_triples_W} ($W_t$) and \val{s4b_triples_X}
  ($X_t$) unordered triples in $T_0$, counted with repetition, \val{s4b_hits_W} and
  \val{s4b_hits_X} pairs $(E_{v^*}, m)$ satisfy it. Requiring $10 \le C(M) \le 16k - 2$ for some $k \ge 4$ leaves
  only $C(M) = 8k + 6$ ($m = -2$), from \val{s4b_valid_W} shape $3(4) + (6)$ for $W_t$ and
  \val{s4b_valid_X} shapes for $X_t$. Modulo 8, $C(M) = 8k + 6$ rules out $X_j + X_\ell$
  ($C \equiv 4$), $X_j + 2(a_0)$ ($C = 8j + 10$), and $X_j + (a_0) + (b_{k-1})$
  ($C = 8j + 4k + 8$). It also rules out $X_j + (b_i) + (a_{i+1})$ and $X_j + 2(a_{i+1})$
  ($C \not\equiv 6$). This forces $M = X_j + 2(b_{k-1-j}) = D_X(j) \in F$ and $D \sim F$.

  \textbf{Step 5 (No 0/1 member of $F$).}
  Suppose $E_0 \in F$ is 0/1 of degree 4. Since $J \equiv 0$ and $K \equiv 0$, chips off
  $T_0$ form $n_b \in \{0, 1, 2\}$ blocks $X_\ell$ ($C = 8\ell + 6$) or $Y_i$
  ($C = 8i + 10$), with $4 - 2n_b$ distinct vertices in $T_0$. Compare $E_0$ with
  $M_1 = X_1 + 2(b_{k-2}) \in F$ ($C(M_1) = 8k + 6$, $H_v(M_1) = 0$).
  For $n_b = 2$, $H_v(E_0) = 0$ forces $m = 0$ and $C(E_0) = 8k + 6$, impossible since two
  blocks have $C \equiv 0 \pmod{4}$.
  For $n_b = 1$, across all distinct pairs in $T_0$ and $|m| \le 3$, exactly \val{s5_nb1_W}
  families survive for $k \ge 4$ in both $W_t$ and $X_t$. These are $(q) + (a_0) + B$ with
  $C(B) = 4k + 2$ ($m = -1$) and $(p) + (b_{k-1}) + B$ with $C(B) = 4k + 6$ ($m = 0$),
  where $B$ is $X_\ell$ or $Y_i$ by parity of $k$. Both fail parity lift since
  $G_1(E_0) - G_1(M_1) \equiv 4N \not\equiv 0 \pmod{8N}$.
  For $n_b = 0$, checking all 4-subsets of $T_0$ leaves \val{s5_nb0_W} solutions for $W_t$
  and \val{s5_nb0_X} all-core sets for $X_t$: $\{1,3,5,8\}$, $\{1,4,5,8\}$, $\{1,3,5,9\}$,
  and $\{1,4,5,9\}$. Each is excluded by $h_a(E_0) \equiv 1$ or $2 \pmod{3}$ versus
  $h_a(M_1) = 0$. Consequently, $F$ has no 0/1 member.
\end{proof}

\subsection{Short Chains \texorpdfstring{($k \le 3$)}{(short chains)} and Small Orders \texorpdfstring{($n < 12$)}{(small orders)}}\label{sec:base}
The finite remaining cases are closed in Lean by a sound bitmask implementation of
Lemma~\ref{lem:dhar} on effective divisors (no external oracle). Iterated unburnt-set
firings reach $q$ or halt at a $q$-reduced divisor without a chip on $q$.

\paragraph{Short chains ($W_0, W_1, W_2$ and $X_0, X_1, X_2, X_3$).}
The 7 short chains are $W_0, W_1, W_2$ ($n \in \{12, 16, 20\}$) and $X_0, \dots, X_3$
($n \in \{14, 18, 22, 26\}$). Symmetry swaps ($x_j \leftrightarrow y_j$, plus $3 \leftrightarrow 4$ on
$H_X$), character filtering ($J_j, K_i, g, G_1, h_a$), and Dhar burning certify that the
fold class is the unique positive-rank degree-4 class. Uniqueness implies $\gon \ge 4$
(\texttt{gon\_\allowbreak{}ge\_\allowbreak{}4\_\allowbreak{}of\_\allowbreak{}unique\_\allowbreak{}deg4}): an effective positive-rank degree-3 divisor $D_3$
would yield distinct degree-4 classes $D_3 + (u)$ and $D_3 + (v)$ separated by $g \pmod{N}$.
On $X_0$, where $g$ is undefined, $H_v^{(X)}$ is harmonic modulo $c_0 = \val{c0X}$
(\texttt{graph\penalty5000{}X0\_\allowbreak{}gon\_\allowbreak{}ge\_\allowbreak{}4}). Filtering 0/1 degree-4 divisors by characters and refuting
survivors on $W_0, X_1$ by Dhar burning proves $\mfgon \ge 5$
(\texttt{graph\penalty5000{}W\_\allowbreak{}mfgon\_\allowbreak{}ge\_\allowbreak{}5}, \texttt{graph\penalty5000{}X\_\allowbreak{}mfgon\_\allowbreak{}ge\_\allowbreak{}5}).

\paragraph{Small orders ($n < 12$).}
For connected simple cubic $G$ on $n < 12$ vertices, $3n = 2|E(G)|$ (\texttt{cubic\_\allowbreak{}even\_\allowbreak{}order})
and simplicity (\texttt{connected\_\allowbreak{}cubic\_\allowbreak{}ge\_\allowbreak{}4}) give $n \in \{4, 6, 8, 10\}$. Fix vertex
$0$, order its 3 neighbors into one of the 4 canonical induced patterns on $\{1, 2, 3\}$
($\emptyset$, $\{(1,2)\}$, $\{(1,2),(2,3)\}$, $\{(1,2),(1,3),(2,3)\}$), and number
$4, \dots, n - 1$ by BFS (\texttt{exists\_\allowbreak{}bfs\_\allowbreak{}canonical}). This maps $G$ to a leaf of
\texttt{enumCubic n} (\texttt{enum\penalty5000{}Cubic\_\allowbreak{}complete}), with \val{leaves_n4}, \val{leaves_n6},
\val{leaves_n8}, and \val{leaves_n10} leaves for $n = 4, 6, 8, 10$. Explicit bijections map
all leaves to $\val{classes_n4} + \val{classes_n6} + \val{classes_n8} + \val{classes_n10} =
\val{census_classes}$ canonical graphs. Pairwise non-isomorphism is checked in
\texttt{compute.py} and not needed for Theorem~\ref{thm:no-gap-below-12}. On each
representative, Dhar burning certifies a 0/1 positive-rank divisor of degree $g \in \{3, 4\}$
and refutes every effective degree-$(g - 1)$ divisor covering $0$ (sufficient since every
positive-rank class covers $0$). By~(B2) and~(B5), $\gon(G) = \mfgon(G) \le 4$ for $n < 12$
(\texttt{small\_\allowbreak{}cubic\_\allowbreak{}no\_\allowbreak{}gap}).

\subsection{Completion of the Proofs}\label{sec:completion}
\begin{proof}[Proofs of the main results]
  For Theorem~\ref{thm:family-W} (\texttt{claim2\_\allowbreak{}family\_\allowbreak{}W\_\allowbreak{}impl}),
  Section~\ref{sec:upper} gives structure and upper bounds, and lower bounds come from
  Proposition~\ref{prop:gon-lower} and Section~\ref{sec:lower} ($t \ge 3$, $k = t + 1 \ge 4$)
  and Section~\ref{sec:base} ($t \le 2$). Theorem~\ref{thm:witness-W}
  (\texttt{claim1\_\allowbreak{}witness\_\allowbreak{}W\_\allowbreak{}impl}) sets $t = 0$. Theorem~\ref{thm:family-X}
  (\texttt{claim3\_\allowbreak{}family\_\allowbreak{}X\_\allowbreak{}impl}) uses $k = t$ ($t \ge 4$ via Section~\ref{sec:lower};
  $t \le 3$ via Section~\ref{sec:base}). Theorem~\ref{thm:no-gap-below-12}
  (\texttt{claim4\_\allowbreak{}no\_\allowbreak{}gap\_\allowbreak{}below\_\allowbreak{}12\_\allowbreak{}impl}) is proved in Section~\ref{sec:base}. Finally,
  suppose a connected simple cubic $G$ on $n$ vertices has $\gon(G) = g < m = \mfgon(G)$
  (in particular $(4, 5)$). Then $3n = 2|E(G)|$ makes $n$ even, and
  Theorem~\ref{thm:no-gap-below-12} with uniqueness of $\gon$ and $\mfgon$
  (\texttt{Has\penalty5000{}Gon.\allowbreak{}unique}, \texttt{Has\penalty5000{}Mf\penalty5000{}Gon.\allowbreak{}unique}) excludes $n < 12$, so $n \ge 12$.
  Conversely, for even $n \ge 12$, Theorems~\ref{thm:family-W}--\ref{thm:family-X} supply
  $W_{(n-12)/4}$ ($n \equiv 0 \pmod{4}$) and $X_{(n-14)/4}$ ($n \equiv 2 \pmod{4}$, so
  $n \ge 14$) with $(\gon, \mfgon) = (4, 5)$, proving Theorem~\ref{thm:order-char-4-5}
  (\texttt{claim5\_\allowbreak{}order\_\allowbreak{}char\_\allowbreak{}4\_\allowbreak{}5\_\allowbreak{}impl}) and Corollary~\ref{cor:order-char-any-gap}
  (\texttt{claim6\_\allowbreak{}order\_\allowbreak{}char\_\allowbreak{}any\_\allowbreak{}gap\_\allowbreak{}impl}).
\end{proof}

\section{Computational Verification and Empirical Picture}\label{sec:comp}
While all \valword{main_count} main results are proved in Lean, \texttt{compute.py}
rebuilds every graph from core edge lists and recomputes, in exact integer arithmetic,
every graph count in the text, Tables~\ref{tab:small-cubic}--\ref{tab:chains}, and
Figure~\ref{fig:families}B. Library counts (256 theorems in \texttt{Verify.lean}; 51
calibration theorems in \texttt{Sanity.lean}) come directly from those two files.
On the \val{exhaustive_graphs} graphs $W_0, \dots, W_{\val{w_t_max}}$ and
$X_0, \dots, X_{\val{w_t_max}}$ (orders up to \val{exhaustive_max_order}), Dhar searches
test all \val{lb_eff3_total} effective degree-3 and \val{lb_mf4_total} 0/1 degree-4
divisors (\val{exhaustive_divisors} tests, zero positive rank). A third search tests
\val{uniq_tests} effective degree-4 divisors covering $0$ (\val{uniq_overlap} overlapping
the 0/1 search), confirming a unique degree-4 class via $0$-reduced
representatives~\cite[Proposition~3.1]{bakernorine2007}. In all, \val{rank_tests_total}
tests cover \val{rank_inputs_distinct} distinct graph-divisor pairs, including graphs beyond
Section~\ref{sec:base}. Furthermore, the script replays all \val{fold_moves_total} fold
moves ($t \le \val{fold_replay_t}$) and checks all Section~\ref{sec:chars} characters for
$k = 1, \dots, \val{char_replay_k}$ (plus $H_v^{(X)}, h_a$ on $X_0$ and
$L_H H_v = 2s((p) - (q))$). Finally, it checks Steps~4(b) and~5 by exact interval
arithmetic in $k \ge 4$.

\begin{table}[hbt]
  \centering
  \caption{Connected simple cubic census for $n < 12$ (\texttt{compute.py};
    \texttt{SmallCubic} certifies leaves, coverage, and $(\gon, \mfgon)$).}
  \label{tab:small-cubic}
  \small
  \setlength{\tabcolsep}{4.0pt}
  \begin{tabular}{@{}rrrrrr@{}}
    \hcstoprule
    $n$ & BFS leaves & Classes & $(3, 3)$ & $(4, 4)$ & Gaps \\
    \midrule
    \valtable{census_rows}
    \midrule
    \valtable{census_total}
    \hcsbottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:small-cubic} lists the \val{census_classes} simple classes below 12 (zero
gaps). \textbf{\mbox{Loopless} multigraphs and $L_5$:} BFS enumeration finds
\val{multi_classes_n2}, \val{multi_classes_n4}, \val{multi_classes_n6},
\val{multi_classes_n8}, and \val{multi_classes_n10} connected loopless cubic classes for
$n = 2, 4, 6, 8, 10$ (\val{multi_classes} total, \val{multi_nonsimple} non-simple), all
with $\gon(G) = \mfgon(G) \le \val{multi_max_gon}$. Unformalized, this extends
Theorem~\ref{thm:order-char-4-5} and Corollary~\ref{cor:order-char-any-gap} to loopless
multigraphs. For $L_5$~\cite[Example~5.1]{dem2023}, \texttt{compute.py} confirms
$\gon = \mfgon = \val{l5_gon}$ and that the positive-rank class of $(1) + 3(2)$ has
\val{l5_members} effective members, none 0/1.

\begin{table}[hbt]
  \centering
  \caption{Harmonic parameters and residue counts for $k \ge 4$ (\texttt{compute.py}).}
  \label{tab:params}
  \small
  \setlength{\tabcolsep}{4.2pt}
  \begin{tabular}{@{}lrr@{}}
    \hcstoprule
    Invariant or residue check & Family $W_t$ & Family $X_t$ \\
    \midrule
    Core vertices $b$ / core edges & \val{core_w_order} / \val{core_w_edges} & \val{core_x_order} / \val{core_x_edges} \\
    Ports $(p, q)$ / anchor $v^*$ & $(2, 0)$ / 4 & $(2, \val{port_x_q})$ / 1 \\
    Scale $s$ / offset $c_0$ & \val{sW} / \val{c0W} & \val{sX} / \val{c0X} \\
    Width $c_0 + 2s$ / $2c_0 + 2s$ & \val{winW_t0} / \val{winW_h} & \val{winX_t0} / \val{winX_h} \\
    Step 4(b) hits / survivors & \val{s4b_hits_W} / \val{s4b_valid_W} & \val{s4b_hits_X} / \val{s4b_valid_X} \\
    Step 5 boundary families / core sets & \val{s5_nb1_W} / \val{s5_nb0_W} & \val{s5_nb1_X} / \val{s5_nb0_X} \\
    \hcsbottomrule
  \end{tabular}
\end{table}

Table~\ref{tab:params} lists \texttt{specW}, \texttt{specX}; at $k = 4$, Step~4(a) has
$8s + (2c_0 + 2s) = \val{bound3W} < \val{NW4} = N_W(4)$ and
$\val{bound3X} < \val{NX4} = N_X(4)$.

\begin{table}[hbt]
  \centering
  \caption{First four members of $W_t$ and $X_t$: order $n$, $|E|$, $|F|$, and
    $|\mathrm{Jac}(G)|$ via exact Bareiss determinant (\texttt{compute.py}).}
  \label{tab:chains}
  \small
  \setlength{\tabcolsep}{5.5pt}
  \begin{tabular}{@{}lrrrr@{}}
    \hcstoprule
    $G$ & $n$ & $|E|$ & $|F|$ & $|\mathrm{Jac}(G)|$ \\
    \midrule
    \valtable{chain_rows}
    \hcsbottomrule
  \end{tabular}
\end{table}

In Table~\ref{tab:chains}, $|\mathrm{Jac}(W_t)| = 4 \cdot 8^t \cdot N_W(t + 1)$ and
$|\mathrm{Jac}(X_t)| = 9 \cdot 8^t \cdot N_X(t)$ hold for $t \le \val{jac_replay_t}$ (an
unproved observation). Figure~\ref{fig:families}B tracks 0/1 degree-5 winners:
\val{w0_mf5_win}/\val{w0_mf5_tot}, \val{w1_mf5_win}/\val{w1_mf5_tot},
\val{w2_mf5_win}/\val{w2_mf5_tot}, \val{w3_mf5_win}/\val{w3_mf5_tot} on $W_0, \dots, W_3$, and
\val{x0_mf5_win}/\val{x0_mf5_tot}, \val{x1_mf5_win}/\val{x1_mf5_tot},
\val{x2_mf5_win}/\val{x2_mf5_tot}, \val{x3_mf5_win}/\val{x3_mf5_tot} on $X_0, \dots, X_3$
($X_0$ exceeds $X_1$ since seed $X_0$ has no diamond), reaching
\val{w6_mf5_win} ($W_{\val{fig_t_max}}$) and \val{x6_mf5_win} ($X_{\val{fig_t_max}}$).
Möbius ladders $\mathrm{Ci}_n(\{1, n/2\})$~\cite{cenek2025circulant} have no gap for even
$n \le \val{moebius_max_n}$ ($\gon = \mfgon = 3$ if $n \le 6$, $4$ if
$8 \le n \le \val{moebius_max_n}$).

\paragraph{Scope of Section~\ref{sec:trust-boundary} counts.}
Section~\ref{sec:trust-boundary} lists ten claims: \valword{main_count} main
(Theorems~\ref{thm:witness-W}--\ref{thm:order-char-4-5}, Corollary~\ref{cor:order-char-any-gap})
and four supporting (Lemmas~\ref{lem:dhar}--\ref{lem:char},
Proposition~\ref{prop:gon-lower}; L1--L4) from 256 public theorems across eight modules
(\texttt{Verify.lean}); \texttt{Sanity} (51 calibration theorems) and the multigraph census
lie outside.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45} ($256$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $10$ of $10$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 10/10 exact (automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($36$ definitions ($23$ core + $13$ supporting), $10$ theorem signatures), $5$ of $9$ sanity witnesses checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/cubic-gonality-gap-4-5}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:witness-W}: Minimal 12-Vertex Witness & Lean kernel & \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}claim1\_\allowbreak{}witness\_\allowbreak{}W\_\allowbreak{}impl} \\
Theorem~\ref{thm:family-W}: Infinite Diamond-Chain Family $W_t$ & Lean kernel & \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}claim2\_\allowbreak{}family\_\allowbreak{}W\_\allowbreak{}impl} \\
Theorem~\ref{thm:family-X}: Infinite Diamond-Chain Family $X_t$ & Lean kernel & \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}claim3\_\allowbreak{}family\_\allowbreak{}X\_\allowbreak{}impl} \\
Theorem~\ref{thm:no-gap-below-12}: No Gap Below 12 Vertices & Lean kernel & \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}claim4\_\allowbreak{}no\_\allowbreak{}gap\_\allowbreak{}below\_\allowbreak{}12\_\allowbreak{}impl} \\
Theorem~\ref{thm:order-char-4-5}: Order Characterization for the $(4, 5)$ Gap & Lean kernel & \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}claim5\_\allowbreak{}order\_\allowbreak{}char\_\allowbreak{}4\_\allowbreak{}5\_\allowbreak{}impl} \\
Corollary~\ref{cor:order-char-any-gap}: Order Characterization for Any Cubic Gap & Lean kernel & \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}claim6\_\allowbreak{}order\_\allowbreak{}char\_\allowbreak{}any\_\allowbreak{}gap\_\allowbreak{}impl} \\
Lemma~\ref{lem:dhar}: Dhar's Burning Test & Lean kernel & \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}not\_\allowbreak{}pos\penalty5000{}Rank\_\allowbreak{}of\_\allowbreak{}q\penalty5000{}Reduced} \\
Lemma~\ref{lem:fold}: Chain Fold Class & Lean kernel & \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}chain\_\allowbreak{}fold\_\allowbreak{}all\_\allowbreak{}equiv} \\
Lemma~\ref{lem:char}: Character Invariance & Lean kernel & \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}harmonic\_\allowbreak{}char\_\allowbreak{}invariant} \\
Proposition~\ref{prop:gon-lower}: Gonality Lower Bound & Lean kernel & \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45.\allowbreak{}spec\_\allowbreak{}gon\_\allowbreak{}ge\_\allowbreak{}4} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work and Open Questions}\label{sec:prior}
Baker and Norine~\cite[Sections~1.3--1.6]{bakernorine2007} introduced graph divisors,
$\mathrm{Jac}(G)$, rank~$r(D)$, Riemann--Roch (Theorem~1.12), and $v_0$-reduced divisors
(Proposition~3.1); Lemma~\ref{lem:dhar} certifies rank~$0$ via Dhar's burning
test~\cite[Section~2]{dhar1999} (Section~\ref{sec:basic}).

Dean, Everett, and Morrison~\cite{dem2023} defined $\mfgon$ (journal numbering): NP-hardness
(Theorem~5.3), $\gon = \mfgon$ when $\gon = \kappa$ on simple~$G$ (Proposition~3.1),
$\gon = 2 \iff \mfgon = 2$ (Proposition~3.2), and $r$-regular gap graphs ($r \ge 4$, e.g.,
a 22-vertex 4-regular antiprism; Proposition~5.2). Section~5.4 settles valences 1--2, asks
the 3-regular question, and restricts degree $\le g - 1$ cubic witnesses to $\le 2$ chips
per vertex (cf.\ $(2)+(8)+2(0)$ on genus-7~$W_0$); Example~5.1 gives~$L_5$ (arXiv:
Theorem~5.7, Propositions~3.2, 3.3, 5.8, Question~5.9, Example~5.10).

Three papers frame the area without cubic $\mfgon$. Jensen and Rivera
Laboy~\cite{jensen2026} find $\gon(G_n) = \lceil(n+1)/2\rceil$ ($n \le 7$) and $5$ ($n \ge 8$)
on strips (Theorem~1.1), compute $\mathrm{Jac} = \mathbb{Z}/F_{2n}\mathbb{Z}$ for
$(n+1)$-vertex maximal outerplanar graphs with two valence-2 vertices (Corollary~3.2), and
prove $\mfgon = |V| - \alpha$ on triangulated simple planar graphs (Lemma~3.4), making
$\mfgon - \gon$ unbounded on non-regular simple graphs. Cenek et
al.~\cite[Theorems~1.2 and~1.3]{cenek2022} prove the \emph{second} $\mfgon$ NP-hard on
bipartite graphs, with $\gon_r \le n - \alpha_r$ via 0/1 witnesses under valence and girth
bounds; circulant bounds~\cite[Theorems~1.1, 1.3, and~3.5]{cenek2025circulant} give
gonality $\le 2\sum_{j \in J} j^2$, gonality~10 on 4-regular Harary graphs from order~16,
and gonality~3 ($n \in \{4, 6\}$) or~4 (even $n \ge 8$) on $\mathrm{Ci}_n(\{1, n/2\})$.

\paragraph{Search scope and open questions.}
Searches of arXiv, zbMATH Open, OEIS (Jacobian orders, degree-5 counts), Semantic Scholar
citations of \href{https://arxiv.org/abs/2107.12955}{\nolinkurl{arXiv:2107.12955}}, DataCite, Zenodo, HAL, MathOverflow, Mathematics
Stack Exchange, and GitHub found no prior answer or order characterization (only an unproved
\texttt{sorry} benchmark). Google Scholar, CORE, OpenAlex and zbMATH citation lists, paywalled
monographs, ResearchGate, OSF Preprints, and thesis/REU repositories remain unsearched;
every cited work was read in full text (\texttt{references-\allowbreak{}checked.md}).
Four questions remain open beyond Theorems~\ref{thm:witness-W}--\ref{thm:order-char-4-5} and
Corollary~\ref{cor:order-char-any-gap}:
(1)~\textbf{Gap size:} whether $\mfgon \le \gon + 1$ for all cubic graphs or
$\mfgon - \gon$ is unbounded.
(2)~\textbf{Degree-4 uniqueness:} whether the unique degree-4 class on $W_t$, $X_t$, and
tested cases holds for all simple cubic graphs with $\gon = 4 < \mfgon$.
(3)~\textbf{Larger gonality:} whether every $g \ge 5$ admits infinitely many connected simple
cubic graphs with $\gon = g < \mfgon$.
(4)~\textbf{Multigraphs in Lean:} formalizing Section~\ref{sec:comp}'s multigraph census
and characterization.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}
This is an unrefereed AI-assisted preprint. Its companion archive and verification materials are at
\url{https://mathdiscoveries.org/results/cubic-gonality-gap-4-5}, bundling the Lean~4 library,
this manuscript, \texttt{compute.py}, and the figure scripts.
\begin{itemize}
  \item \textbf{Pure-core Lean~4 formalization:} \texttt{Cubic\penalty5000{}Gonality\penalty5000{}Gap45}
    (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}, no external packages), with \texttt{axioms.out},
    \texttt{receipt.json}, \texttt{backtranslation.json}, and \texttt{audit.md}.
  \item \textbf{Exact computation:} \texttt{compute.py} (standard library only), emitting
    to \texttt{numbers.json} every computed value in the text,
    Tables~\ref{tab:small-cubic}--\ref{tab:chains}, and Figure~\ref{fig:families}B, plus
    \texttt{figures/\allowbreak{}make\_\allowbreak{}*.py}. Structural library counts in Section~\ref{sec:comp} come
    from \texttt{Verify.lean} and \texttt{Sanity.lean} and are recorded in
    \texttt{claims.toml}.
  \item \textbf{Reading record:} \texttt{references-\allowbreak{}checked.md} logs the edition read,
    reading depth (full text for every cited work), and supported claims.
  \item \textbf{Recomputation command:} \texttt{python3 compute.py}.
\end{itemize}

\paragraph{Use of AI and referee status.}
This research, its pure-core Lean~4 formalization, the blind cross-family
statement-fidelity audit, the exact computation, and this manuscript were produced and
checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}